\documentclass[10pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{mathpazo}
\usepackage[scaled=0.92]{helvet}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[a4paper,left=26mm,right=26mm,top=27mm,bottom=25mm]{geometry}
\usepackage{array,float}
\usepackage[section]{placeins}
\usepackage{microtype,booktabs,graphicx,xcolor,titlesec,fancyhdr,caption}
\usepackage[colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent]{hyperref}
\definecolor{accent}{HTML}{1F3A68}
\hypersetup{pdftitle={The shape of a cell: what a discretization leaves behind},pdfauthor={Pedro Caceres}}
\titleformat{\section}{\sffamily\bfseries\large\color{accent}}{\thesection.}{0.5em}{}
\titleformat{\subsection}{\sffamily\bfseries\normalsize}{\thesubsection.}{0.5em}{}
\newtheorem{theorem}{Theorem}

\newtheorem{proposition}{Proposition}

\theoremstyle{remark}
\newtheorem{remark}{Remark}
\newcommand{\R}{\mathbb{R}}

\newcommand{\Var}{\operatorname{Var}}
\newcommand{\w}{\widehat w}
\newcommand{\ph}{\widehat\varphi}

\begin{document}
\thispagestyle{empty}
\noindent{\sffamily\footnotesize\color{accent}THE DISCRETIZATION OF REALITY \,$\cdot$\, PART V \hfill PREPRINT \,$\cdot$\, 28 December 2026}\\[-6pt]
\noindent{\color{accent}\rule{\textwidth}{1.2pt}}
\vspace{4pt}

{\raggedright\sffamily\bfseries\LARGE The shape of a cell: what a discretization leaves behind\par}
\vspace{9pt}
\noindent{\sffamily\bfseries Pedro Caceres}\\[2pt]
{\small Universidad Europea de Valencia, Valencia, Spain\\
\href{mailto:pedrojesus.caceres@universidadeuropea.es}{pedrojesus.caceres@universidadeuropea.es} \,$\cdot$\, ORCID \href{https://orcid.org/0000-0002-6540-8993}{0000-0002-6540-8993} \,$\cdot$\, \href{https://pedrocaceres.ai}{pedrocaceres.ai}}
\vspace{8pt}

\noindent\colorbox{accent!6}{\parbox{\dimexpr\textwidth-2\fboxsep}{\small\textbf{\sffamily Abstract.}
A field on the continuum is recorded by one number per cell and then rebuilt by a filling, a fixed density placed in every cell. We ask which part of the resulting error can be removed by local corrections on the lattice and which part cannot. For an equation with constant coefficients the answer depends only on the values of the Fourier transform of the filling on the complex cone where the symbol of the equation vanishes. Two fillings leave the same trace if and only if they differ by the operator applied to a function supported in the cell. For the Laplace operator the trace consists of the harmonic multipoles of the filling. A round filling has none, so all its errors are local, to every order. Otherwise the symmetry of the lattice fixes the first multipole: degree $4$ for the square, cubic and hypercubic lattices, $6$ for the triangular lattice and for the $D_4$ lattice in four dimensions. If the record is a square average, the average leaves a trace of its own, and a positive filling with weight near the middle of the edges cancels its first term. For the wave operator the direct term behaves differently. No filling with compact support removes the trace, and a positive filling leaves one at order $a^2$. The predicted orders are confirmed numerically.

}}

\section{The question}
A discretization replaces a field by a list of numbers. Using the list again as a field requires a rule that fills the space between the numbers. Part~IV of this series \cite{PartIV} studied one such rule in a model of lattice gauge theory. There the filling was a product of two equal profiles in a square cell. This part removes the model and the product form and asks three general questions.
\begin{enumerate}\setlength{\itemsep}{1pt}
\item Which errors of the rebuilt field can be corrected on the lattice, by local terms, and which cannot?
\item How does the answer depend on the filling, on the shape of the cell and on the equation?
\item What does the act of measuring, that is, of averaging over a cell, add to the error?
\end{enumerate}
The answers are Theorem~\ref{thm:cone} (a criterion on the zero set of the symbol), Theorem~\ref{thm:class} (when two fillings are equivalent), Theorem~\ref{thm:round} (round fillings leave no trace for the Laplace operator), Proposition~\ref{prop:symmetry} (the role of the lattice), Proposition~\ref{prop:chain} (the role of the average) and Theorem~\ref{thm:light} (the wave operator).

\paragraph{Earlier work.} The effect of the lattice on rotational symmetry is well studied. Chow \cite{Chow1998} compares discretized Laplace operators on root lattices and finds that the $D_4$ lattice in four dimensions is the only one that is isotropic at order $a^2$. Smeared operators that recover rotational symmetry are studied in \cite{Davoudi2012}, and isotropic discrete Laplace operators in \cite{Thampi2012}. That a round charge acts at a distance as a point is Newton's theorem. The step taken here is to treat the filling as a variable, to separate its errors into a local part and a trace, and to describe the trace. Conflicts between regular lattices and Lorentz symmetry are discussed in \cite{BHS2006,Hossenfelder2015}. We have made a small number of literature queries, which do not establish priority.

\section{Setting}\label{sec:setting}
Let $\Lambda\subset\R^D$ be a lattice whose cells have volume one, in units of the spacing $a$, and let $\Lambda^*$ be its dual. A record is a function $\varphi_n$ on $\Lambda$. A \emph{filling} is a bounded function $w$ with compact support and $\int w=1$. The rebuilt field is $F_w(x)=\sum_n\varphi_n\,w(x-n)$. Its Fourier transform at $\kappa+K$, with $K\in\Lambda^*$, is $\ph(\kappa)\,\w(\kappa+K)$.

Let $p$ be a real homogeneous polynomial, the symbol of an operator $P$ with constant coefficients. The quadratic functional $\langle F,P^{-1}F\rangle$ appears as an energy, as an effective action or as a correlation function. On the lattice it is governed by
\begin{equation}\label{eq:G}
G_w(\kappa)=\sum_{K\in\Lambda^*}\frac{E(\kappa+K)}{p(\kappa+K)},\qquad E(\kappa)=\w(\kappa)\,\w(-\kappa).
\end{equation}
For real $\kappa$, $E=|\w|^2$. In the continuum the function is $1/p(\kappa)$. A term of the functional that couples only cells within a fixed distance contributes a trigonometric polynomial in $\kappa$. Near $\kappa=0$ these reproduce every polynomial to any given order. We call such corrections \emph{local}. The part of $G_w-1/p$ that is not a polynomial, order by order in $\kappa$, is the \emph{trace} of the filling. A momentum $q$ of the continuum corresponds to $\kappa=aq/2\pi$, so a term of degree $j$ in $\kappa$ is of order $a^j$.

\section{The criterion}
Let $V=\{\kappa\in\mathbb C^D:\ p(\kappa)=0\}$. Let $K_{2j}(\kappa)$ be the homogeneous polynomial of degree $2j$ in the expansion $\log E(\kappa)=2\sum_{j\ge1}\frac{(-1)^j(2\pi)^{2j}}{(2j)!}K_{2j}(\kappa)$. It is the cumulant of order $2j$ of $w$ in the direction $\kappa$.

\begin{theorem}\label{thm:cone}
Let $p$ be elliptic and without repeated factors over $\mathbb C$. The trace of $w$ vanishes to all orders if and only if
\begin{equation}\label{eq:cone}
\w(\kappa)\,\w(-\kappa)=1\quad\text{for all }\kappa\in V,
\end{equation}
that is, if and only if every $K_{2j}$ vanishes on $V$. If $K_{2j}$ vanishes on $V$ for $2j<J$ and $K_J$ does not, the trace begins with the term $\frac{2(-1)^{J/2}(2\pi)^J}{J!}\,K_J(\kappa)/p(\kappa)$.
\end{theorem}
\begin{proof}
The sum $\sum_K|\w(\kappa+K)|^2$ converges locally uniformly, because it is the Fourier series of the finitely many overlaps $\int w(x)w(x-n)\,dx$; the same holds near $\kappa=0$ for complex $\kappa$. Since $p(\kappa+K)\ne0$ for $K\neq0$ and small $\kappa$, the terms with $K\ne0$ form an analytic function there, and all its Taylor polynomials are local. The trace is therefore that of $(E-1)/p$. The function $E-1$ is entire. Let $E_j$ be its homogeneous part of degree $j$. The function $E_j/p$ is homogeneous of degree $j-\deg p$, so it is a polynomial to the order considered only if $p$ divides $E_j$. If the trace vanishes to all orders, $p$ divides every $E_j$ and $E=1$ on $V$. Conversely, if $E=1$ on $V$, then each $E_j$ vanishes on $V$, because $V$ is a cone, and $p$ divides $E_j$ because it has no repeated factors. The statement on cumulants follows by taking logarithms degree by degree.
\end{proof}

When a filling is used linearly, as in $u=P^{-1}F_w$, the same argument holds with $\w(\kappa)=1$ on $V$ in place of \eqref{eq:cone}. In this form the equivalence of fillings has a simple description.

\begin{theorem}\label{thm:class}
Let $p$ have no repeated factors, and let $w_1,w_2$ be fillings. Then $\w_1=\w_2$ on $V$ if and only if
\begin{equation}\label{eq:class}
w_1-w_2=P\,u
\end{equation}
for a distribution $u$ with compact support, contained in the convex hull of the supports of $w_1$ and $w_2$. In that case the solutions of $PU=F_{w_1}$ and $PU=F_{w_2}$ differ by $\sum_n\varphi_n\,u(x-n)$. If $u$ is supported in the cell, the solutions agree outside the supports of the copies of $u$.
\end{theorem}
\begin{proof}
If \eqref{eq:class} holds, $\w_1-\w_2$ is a multiple of $p\,\widehat u$ and vanishes on $V$. Conversely, a polynomial without repeated factors divides every entire function that vanishes on its zero set, and the quotient $(\w_1-\w_2)/p$ is the transform of a distribution with compact support in the same convex hull \cite[Section~7.3]{Hormander}. The last statements follow from linearity.
\end{proof}

A filling therefore matters only modulo the operator. All the information that it adds outside its own cell is its restriction to the cone $V$.

\section{The Laplace operator}
For $p=|\kappa|^2$ the cone is $\kappa_1^2+\dots+\kappa_D^2=0$. A homogeneous polynomial vanishes on it if and only if it has no harmonic component of its own degree.

\begin{theorem}\label{thm:round}
Let $D\ge2$. If $w$ depends only on $|x|$, its trace for the Laplace operator vanishes to all orders. More generally this holds for the operator with symbol $\kappa^{\mathsf T}A\kappa$, $A>0$, if $w$ depends only on $x^{\mathsf T}A^{-1}x$.
\end{theorem}
\begin{proof}
If $w$ is invariant under rotations, $\w$ is an entire function of $|\kappa|^2$. On the cone it equals $\w(0)=1$, and Theorem~\ref{thm:cone} applies. The second case follows by a linear change of variables.
\end{proof}

In physical terms this is Newton's theorem: outside a round drop the potential is that of a point. The filling then affects only the interaction of neighbouring cells, and that is a local term.

\begin{remark}\label{rem:correction}
In \cite{Orders} it was shown that no filling of product form $w(s)w(t)$ removes the trace to all orders. Theorem~\ref{thm:round} does not contradict that result, because a round filling of a square cell is not a product. The restriction to products is essential there.
\end{remark}

\begin{remark}
The condition of no repeated factors matters. For the biharmonic operator, $p=|\kappa|^4$, the expansion of $E$ contains $-4\pi^2\sigma^2|\kappa|^2$, where $\sigma^2$ is the variance along an axis of a round filling. Division by $|\kappa|^4$ leaves $-4\pi^2\sigma^2/|\kappa|^2$, which is not local. A positive filling leaves a trace of order $a^2$ for the equation of an elastic plate, even when it is round.
\end{remark}

\subsection{The role of the lattice}
Let $W$ be the point group of $\Lambda$ and let $\ell(W)$ be the smallest positive degree of a harmonic polynomial invariant under $W$.

\begin{proposition}\label{prop:symmetry}
If the filling has the symmetry $W$, its trace for the Laplace operator begins at degree $J\ge\ell(W)$. The directional error of a mass, read from the pole of $1/(\text{const}+G_w)$, is then of order $a^{\ell(W)}$ in general. For a round filling it is of order $a^{\ell(W)+2}$ in general, and local terms can remove it.
\end{proposition}
\begin{proof}
The cumulants $K_{2j}$ are invariant polynomials. Below degree $\ell(W)$ they have no harmonic component of top degree. The first trace term is of degree $\ell-2$ in $\kappa$, and it shifts $1/\rho^2$ on the pole $|\kappa|^2=-\rho^2$, so the relative error of $\rho$ is of degree $\ell$. For a round filling the first term that depends on the direction is an invariant polynomial of degree $\ell$.
\end{proof}

\begin{table}[ht]\centering\small
\caption{Degrees up to $12$ in which invariant harmonic polynomials exist, from the Molien series of the group. The first is $\ell(W)$.}\label{tab:groups}
\begin{tabular}{@{}llrl@{}}\toprule
lattice & dimension & order of $W$ & degrees\\\midrule
square & $2$ & $8$ & $4,\,8,\,12$\\
triangular & $2$ & $12$ & $6,\,12$\\
cubic (simple, body-centred, face-centred) & $3$ & $48$ & $4,\,6,\,8,\,10,\,12$\\
hypercubic & $4$ & $384$ & $4,\,6,\,8,\,10,\,12$\\
$D_4$ (cells are $24$-cells) & $4$ & $1152$ & $6,\,8,\,12$\\\bottomrule
\end{tabular}
\end{table}

In the plane the triangular lattice gains two orders over the square one. In three dimensions no lattice with cubic symmetry has this gain. In four dimensions $D_4$ has it, in agreement with the special role found in \cite{Chow1998}.

\subsection{Numerical check}
Four pairs of cell and filling were compared, all with smooth fillings (Figure~\ref{fig:orders}). The functional was evaluated on the pole $\kappa=i\rho(\cos\theta,\sin\theta)$ with $\rho=ma/2\pi$, and the spread over $\theta$ of the resulting mass is $\frac{\rho^2}2(\max G_w-\min G_w)$ to leading order. No local correction was applied.

\begin{table}[ht]\centering\small
\caption{Relative spread of the mass over directions. The order is measured between the first two columns.}\label{tab:orders}
\begin{tabular}{@{}lrrrrr@{}}\toprule
cell, filling & $ma=\frac14$ & $\frac12$ & $1$ & order & predicted\\\midrule
square, drops near the corners & $3.41\times10^{-6}$ & $5.55\times10^{-5}$ & $9.41\times10^{-4}$ & $4.02$ & $4$\\
square, round & $2.81\times10^{-8}$ & $1.79\times10^{-6}$ & $1.12\times10^{-4}$ & $5.99$ & $6$\\
hexagon, drops near the corners & $3.02\times10^{-10}$ & $2.75\times10^{-8}$ & $3.82\times10^{-6}$ & $6.51$ & $6$\\
hexagon, round & $4.20\times10^{-11}$ & $1.07\times10^{-8}$ & $2.70\times10^{-6}$ & $7.99$ & $8$\\\bottomrule
\end{tabular}
\end{table}

The third row has not reached its asymptotic order. The prediction for the leading term can be tested directly. In the plane, if $M_\ell=\int w\,|x|^\ell\cos\ell(\phi-\phi_0)\,dx$ is the first harmonic moment, the spread caused by the trace is
\begin{equation}\label{eq:amplitude}
\frac{2\,|M_\ell|}{\ell!\,2^{\ell-1}}\,(ma)^\ell .
\end{equation}
For the third row $M_6=0.48^6$ and \eqref{eq:amplitude} gives $2.59\times10^{-10}$ at $ma=\frac14$. The measured spread minus that of the round filling, whose directional error comes from the local terms, is $2.60\times10^{-10}$. For the first row \eqref{eq:amplitude} gives $3.39\times10^{-6}$, and the data give $3.41\times10^{-6}$.

\begin{figure}[ht]\centering
\includegraphics[width=.97\textwidth]{p5_fig1_orders.png}
\caption{Left: four fillings, darker where the density is larger. Right: spread of the mass over directions. The orders in the legend are the predicted ones.}\label{fig:orders}
\end{figure}

\section{Measuring and filling}\label{sec:chain}
So far the record was given. If it is obtained from a field by a window, $\varphi_n=\int\chi(x-n)F(x)\,dx$, the rebuilt field has the transform
\begin{equation}\label{eq:chain}
\widehat F_w(\kappa)=\w(\kappa)\sum_{K\in\Lambda^*}\widehat\chi(-\kappa-K)\,\widehat F(\kappa+K).
\end{equation}
Three kinds of loss appear.
\begin{enumerate}\setlength{\itemsep}{1pt}
\item The terms with $K\neq0$ are aliases. They are absent when the result is averaged over the position of the lattice, and they are small for smooth $F$. For a single record they cannot be undone: any field whose windowed averages vanish is invisible.
\item The factor $\w(\kappa)\widehat\chi(-\kappa)$ is $1$ plus a power series. For the rebuilt field itself all its terms are derivatives of $F$, which are local corrections.
\item For a quantity that contains $P^{-1}$, the values of $\w\,\widehat\chi$ on the cone $V$ remain. The window and the filling enter in the same way, and their harmonic cumulants add.
\end{enumerate}

\begin{proposition}\label{prop:chain}
For the average over the unit square the quartic harmonic moment is $\int_{\rm cell}(x^4-6x^2y^2+y^4)\,dx\,dy=-\frac1{60}$. A round filling does not change the order $a^4$ of the directional error of the chain. The error is of order $a^6$ if the filling has the symmetry of the square and quartic harmonic moment $+\frac1{60}$. No positive filling of product form $w(s)w(t)$, even in $s$, has this moment. Positive fillings that are not products can have it.
\end{proposition}
\begin{proof}
The first statement is an integral. With square symmetry the harmonic part of $K_4$ is the harmonic part of the fourth moment, because $\int(x+iy)^2w=0$. For a product filling the harmonic moment is $2k_4$, where $k_4=m_4-3m_2^2$ is the cumulant of the profile. On $[-\frac12,\frac12]$, $m_4\le\frac14m_2$, so $k_4\leq\frac14m_2-3m_2^2\le\frac1{192}<\frac1{120}$. For the last statement, take four equal round drops with centres at distance $r$ from the centre of the cell, towards the middle of the edges, with total weight $\omega$, and one round drop at the centre with weight $1-\omega$. By the mean value property of harmonic functions the moment is $\omega r^4$. For $r=0.38$ and $\omega=0.7993$ it equals $\frac1{60}$, and drops of radius $0.12$ fit in the cell.
\end{proof}

The compensating filling puts most of the weight near the edges and the rest in the middle (Figure~\ref{fig:chain}a). A second option is to change the measurement: with a round window and a round filling the factor $\w\,\widehat\chi$ is a function of $|\kappa|^2$ alone, and the chain has no directional error at any order.

\begin{table}[ht]\centering\small
\caption{Chain ``measure, then fill'' in the square cell, averaged over the position of the lattice: half the spread of $\w\,\widehat\chi$ over directions on $|\kappa|^2=-(ma/2\pi)^2$.}\label{tab:chain}
\begin{tabular}{@{}llrrrr@{}}\toprule
window & filling & $ma=\frac14$ & $\frac12$ & $1$ & order\\\midrule
square & uniform & $6.81\times10^{-7}$ & $1.10\times10^{-5}$ & $1.84\times10^{-4}$ & $4.02$\\
square & round & $3.40\times10^{-7}$ & $5.48\times10^{-6}$ & $9.05\times10^{-5}$ & $4.01$\\
square & cross & $4.60\times10^{-11}$ & $2.95\times10^{-9}$ & $1.91\times10^{-7}$ & $6.00$\\
round & round & \multicolumn{3}{c}{zero to rounding ($<10^{-13}$)} & \\\bottomrule
\end{tabular}
\end{table}

\begin{figure}[ht]\centering
\includegraphics[width=.97\textwidth]{p5_fig2_chain_light.png}
\caption{(a) The cross filling of Proposition~\ref{prop:chain}. (b) Table~\ref{tab:chain}, square window. (c) Signal of one cell of space-time with a round filling, seen along a light ray. The dashed line is the signal of a point.}\label{fig:chain}
\end{figure}

\section{The wave operator}\label{sec:light}
Let now $\kappa=(\kappa_0,\kappa')$ and $p=\kappa_0^2-|\kappa'|^2$, with one time and $D-1\ge1$ space dimensions. The cone $V$ has real points, the directions of light. We consider only the direct term $E(\kappa)/p(\kappa)$ of \eqref{eq:G}. The other terms have further singularities, which accumulate at $\kappa=0$ in general and are a separate difficulty.

\begin{theorem}\label{thm:light}
Let $w$ be a filling of a cell of space-time.
\begin{enumerate}\setlength{\itemsep}{1pt}
\item The function $(E-1)/p$ is not analytic at $\kappa=0$. The trace never vanishes to all orders.
\item If $w\ge0$, the trace begins at order $a^2$. On the light ray $\kappa=t\,n$, with $n=(1,\nu)$ and $|\nu|=1$,
\begin{equation}\label{eq:light}
E(tn)=1-4\pi^2t^2\,\Var_w(n\cdot x)+O(t^4),\qquad \Var_w(n\cdot x)>0 .
\end{equation}
\end{enumerate}
\end{theorem}
\begin{proof}
If $(E-1)/p$ were analytic at $0$, then $E(tn)=1$ for small real $t$ and every light direction $n$. The function $t\mapsto E(tn)$ is analytic on the whole real line, so it would be equal to $1$ everywhere. But $\w(tn)$ is the Fourier transform of the projection of $w$ on the line spanned by $n$, which is an integrable function, and it tends to zero as $t\to\infty$ by the Riemann--Lebesgue lemma. This is a contradiction. For the second part, $w$ is a probability density, \eqref{eq:light} is its expansion in moments, and the variance of a density along any direction is positive. Hence the quadratic part of $E$ does not vanish on $V$, and $p$ does not divide it.
\end{proof}

The difference from the Laplace operator is geometric. Rotations form a compact group, and a cell can contain a density that is invariant under them. Lorentz transformations do not, and no density with compact support is invariant. A light signal emitted by one cell arrives spread over the projection of the cell on the light ray. For the round filling of Figure~\ref{fig:chain}c the standard deviation of the arrival time is $0.2595\,a$, in units with the speed of light equal to one, and the amplitude at frequency $f$ is $1-1.33\,(fa)^2$ to second order.

Two limits of this statement should be kept in mind. It concerns fillings of a regular lattice with a fixed shape, and not every discrete model of space-time. Random sets of points can respect Lorentz symmetry in a statistical sense \cite{BHS2006}. It is also a statement about a mathematical reconstruction, and it makes no claim on whether physical space-time is discrete.

\section{Summary of the answers}
\begin{table}[ht]\centering\small
\caption{What can be recovered when a field is recorded by cells and rebuilt.}\label{tab:summary}
\begin{tabular}{@{}p{.33\textwidth}p{.60\textwidth}@{}}\toprule
part of the error & how it can be treated\\\midrule
powers of $|\kappa|^2$ and other polynomials & local corrections, to any chosen order\\
harmonic multipoles of the filling & absent for a round filling; otherwise from degree $\ell(W)$\\
harmonic multipoles of the window & absent for a round window; otherwise compensated by the filling, order by order\\
aliases & small for smooth fields; not recoverable from one record\\
spread along light rays & not removable by a filling of compact support; of order $a^2$ if the filling is positive\\\bottomrule
\end{tabular}
\end{table}
A practical rule follows for problems governed by the Laplace operator. Use a round filling if the record is given. If the measurement can be chosen, use a round window too. If the record consists of square averages, use a filling whose quartic harmonic moment is $+\frac1{60}$. If the lattice can be chosen, use the triangular lattice in the plane and $D_4$ in four dimensions.

\section{Status and open points}
The theorems and propositions have the proofs given here, and these have not been checked by a second person. The orders in Tables~\ref{tab:orders} and \ref{tab:chain} are numerical confirmations in the plane. The three- and four-dimensional entries of Table~\ref{tab:groups} are results about symmetry, without a simulation.
\begin{enumerate}\setlength{\itemsep}{1pt}
\item \emph{Equations.} The operators have constant coefficients and a homogeneous symbol. Variable coefficients, boundaries and nonlinear equations are not covered.
\item \emph{Existence of an exact lattice.} The statements are order by order in $a$. No bound uniform in the order is given.
\item \emph{Converse for round fillings.} Theorem~\ref{thm:class} describes all fillings equivalent to a round one in the linear case. The solutions of the quadratic condition \eqref{eq:cone} are not classified.
\item \emph{Irregular cells.} For cells of varying shape the trace varies from cell to cell. Whether it averages out is open.
\end{enumerate}

\section*{Acknowledgements}
The question of how a filling enters the error came from correspondence with Tatsuhiro Misumi on Part~IV.

\section*{Code availability}
The code is available on request from the author at \href{mailto:pedrocaceres@pedrocaceres.ai}{pedrocaceres@pedrocaceres.ai}.

\section*{Use of AI tools}
The derivations, computations, code and drafting were carried out with the assistance of Claude (Anthropic; model Opus 5.6). The author directed the work and is responsible for the content.

\FloatBarrier

\end{document}